\documentclass[11pt]{article}
\usepackage[letterpaper,top=.96in,bottom=.93in,left=.97in,right=.97in,headheight=16pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,graphicx,tikz}
\definecolor{ink}{HTML}{142F45}
\definecolor{teal}{HTML}{006965}
\definecolor{slate}{HTML}{455E6D}
\definecolor{pale}{HTML}{E8F3F0}
\definecolor{warm}{HTML}{A74720}
\definecolor{mist}{HTML}{EEF2F5}
\definecolor{link}{HTML}{035987}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=teal,citecolor=link,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Sparse pentagons and hypergraphs of girth six},pdfsubject={Proposed proofs for independent verification},pdfauthor={}}
\makeatletter
\def\ps@research{\def\@oddhead{\small\sffamily\color{slate}\textcolor{teal}{\bfseries P000083}\quad Sparse pentagons\hfill 12 DECEMBER 2026}
\let\@evenhead\@oddhead
\def\@oddfoot{\small\sffamily\color{slate}Extremal combinatorics\enspace / \enspace Research draft\hfill\bfseries\textcolor{teal}{\thepage}}\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3.4ex plus -1ex minus -.2ex}{1.5ex plus .2ex}{\raggedright\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.8ex minus -.2ex}{1.0ex plus .2ex}{\raggedright\sffamily\large\bfseries\color{teal}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-2.3ex}{.7ex}{\raggedright\sffamily\normalsize\bfseries\color{ink}}}
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.75em}}
\renewcommand{\@makecaption}[2]{\vskip6pt\small\color{slate}\noindent\textsf{\color{teal}\bfseries #1}\hspace{.7em}#2\par}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}

\newcommand{\ls}{\log^*}
\newcommand{\tower}{\operatorname{tow}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\projectref}[3]{%
  \emph{#2}. Proofs and People, project~\href{https://proofsandpeople.org/project/#1}{\textsf{#1}} (2026). #3%
  Accessed 13 December 2026. \mbox{\href{https://proofsandpeople.org/project/#1}{\sffamily https://proofsandpeople.org/project/#1}}}

\newcommand{\why}[1]{\par\medskip\noindent\textsf{\bfseries\color{teal}#1}\enspace\ignorespaces}
\tikzset{every picture/.style={font=\small\sffamily,text=ink,line cap=round,line join=round},vtx/.style={circle,draw=ink,fill=white,minimum size=5.6pt,inner sep=0pt,line width=.8pt},pt/.style={circle,fill=ink,inner sep=2.15pt},main/.style={draw=teal,line width=1.45pt},thinmain/.style={draw=teal,line width=.9pt},under/.style={draw=slate!70,line width=.8pt},accent/.style={draw=warm,line width=1.45pt},box/.style={rounded corners=3pt,fill=pale,draw=teal!50,align=center,inner sep=5pt},tag/.style={font=\footnotesize\sffamily,align=center}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Overview}{front}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
{\sffamily\bfseries\color{teal} EXTREMAL COMBINATORICS\hfill \href{https://proofsandpeople.org/project/P000083}{Proofs and People\enspace / \enspace P000083}}\par
{\color{teal}\rule{\linewidth}{.7pt}}\par\vspace{5pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont\color{ink}\raggedright Sparse pentagons and hypergraphs of girth six\par}\vspace{4pt}
A linear triple system with $m$ edges on $n$ vertices contains many loose pentagons once $m$ substantially exceeds $n^{3/2}$. We quantify the gain over $m^6/n^7$ and give constructions within a factor $(n^2/m)^{o(1)}$ of that scale. We also estimate the minimum number of pentagons in a graph far from triangle-free.

When Berge cycles of lengths two through five are all excluded, a finer analysis of five-step returns gives
\[
               m=O\big(n^{3/2}/(\log n)^{1/8}\big).
\]
This upper bound is compatible with Conlon's conjectured lower exponent.
\begin{center}
\begin{tikzpicture}

\foreach \i in {0,...,4}{
\pgfmathtruncatemacro{\j}{\i+1}
\draw[thinmain,fill=pale] (1.5*\i,0)--(1.5*\i+.75,1)--(1.5*\j,0)--cycle;
\node[pt] at (1.5*\i+.75,1){};}
\foreach \i in {0,...,5}{\node[pt] at (1.5*\i,0){};\node[below] at (1.5*\i,-.07){$x_{\i}$};}
\draw[accent,->] (7.5,-.64) .. controls (6,-1.47) and (1.5,-1.47).. (0,-.64);

\end{tikzpicture}\par\vspace{3pt}
\begin{minipage}{.94\linewidth}\small\color{slate}Every step in the shadow belongs to a designated triangle. Compare the event that $x_5=x_0$ with the coarser event that the two vertices lie in the same cell of a partition.\end{minipage}
\end{center}
\vfill
\renewcommand{\contentsname}{Contents}
\begingroup\setlength{\parskip}{1pt}\small\tableofcontents\endgroup
\vfill
{\color{slate}\hrule height .4pt}\par
{\small\color{slate}AI-generated research draft \enspace / \enspace 12 December 2026. The arguments and priority claims are open to independent verification. Project references updated 13 December 2026.}\par
\endgroup
\clearpage

\section*{Counting pentagons at two scales}

Mark edge-disjoint triangles in a graph and keep only their edges. The marked triangles form a linear triple system, and the retained graph is its two-dimensional shadow. A closed five-walk in this graph might retrace an edge. Even a simple pentagon might use two sides of the same marked triangle. If one wishes to count loose pentagons in the triple system, one must rule out additional intersections involving the third vertices. These distinctions explain the two parameters in the first section.

Mubayi and Solymosi~\cite{2501.15861} obtained the scale $m^6/n^7$ for the triple-system problem and $\varepsilon^6 n^5$ for the graph problem. Zhang, Guo, Liu, Hu, Ma and Hong~\cite{2612.07047} subsequently proved that the normalized count diverges in the sparse supersaturation regime. In particular, they already ruled out a constant-factor estimate there. Here we quantify this divergence and produce examples with a subpower loss. The examples use the full clique packing in~\cite[Theorem~1.5]{pnp-P000076}. The lower bounds use the rooted graphs of~\cite{2612.07047} together with a stationary walk.

\why{Why the threshold is delicate.}
At $m=n^{3/2}$, the expression $m^6/n^7$ equals $n^2$. Each of $m$ triangles can generate a retracing five-walk by taking a detour at a vertex of degree on the scale $\sqrt n$. These walks alone can be of order $n^2$. This is why a walk count can be sharp in its exponent and still give little direct information on genuine pentagons. The graph removal result at this scale builds on Conlon, Fox, Sudakov and Zhao~\cite{2004.10180}.

In the last section we impose the stronger assumption that there is no Berge cycle of length at most five. We can then use the geometry of short paths to gain a power of a logarithm in the upper bound on the number of triples. For lower constructions see Araujo-Pardo, Kiss and Sz\H onyi~\cite{2310.12137} and Parvatov~\cite{2601.06374}. The upper bound here leaves open Conlon's Conjecture~4.4~\cite{2608.01525}. An additive version of this entropy argument counts solutions of linear equations in sparse sets~\cite[Sections~2 and~3]{pnp-P000080}.

\section{Quantitative statements and their range}
Let $P_5(G)$ be the number of simple, unlabelled pentagons in a graph $G$, and let $\tau(G)$ be the least number of edges whose deletion makes $G$ triangle-free. In a linear triple system, any two triples meet in at most one vertex. A \emph{loose pentagon} consists of the triples $\{v_i,v_{i+1},w_i\}$ for $i$ modulo five, where all ten vertices are distinct. Write $F(n,m)$ for the minimum number of loose pentagons in an $n$-vertex linear triple system with $m$ triples.

Write $\ls x$ for the number of iterations of $\log_2$ needed to reach a value at most one, and take $\log$ without a subscript to mean the natural logarithm. All constants below are positive and absolute unless a dependence is indicated.

\begin{theorem}\label{thm:graph}
For all sufficiently small $\varepsilon>0$ and all integers $n\ge\varepsilon^{-2}$,
\[
 \exp\!\big(c\ls(1/\varepsilon)\big)
 \ \le\
 \min_{\substack{|V(G)|=n\\ \tau(G)\ge\varepsilon n^2}}
 \frac{P_5(G)}{\varepsilon^6 n^5}
 \ \le\
 \exp\!\big(C(\log(1/\varepsilon))^{5/6}\big).
\]
Both bounds extend to $n\ge a\varepsilon^{-2}$ for fixed $a>0$, with constants depending on $a$.
\end{theorem}

\begin{theorem}\label{thm:triple}
Put $R=n^2/m$ and $S=m^2/n^3$. For $\min(R,S)$ sufficiently large,
\[
 \exp\!\big(c\ls(\min(R,S))\big)
 \ \le\ \frac{F(n,m)}{m^6/n^7}\
 \le\ \exp\!\big(C(\log R)^{5/6}\big).
\]
The upper bound holds whenever $S\ge1$ and $R$ is sufficiently large.
\end{theorem}

Mubayi and Solymosi~\cite[Theorems 1.1 and 1.3]{2501.15861} proved lower bounds of order $m^6/n^7$ and $\varepsilon^6 n^5$ in their respective parameter ranges. Zhang, Guo, Liu, Hu, Ma and Hong~\cite[Theorems 1 and 2]{2612.07047} showed that $F(n,m)/(m^6/n^7)$ tends to infinity as $\min(R,S)\to\infty$ and bounded this ratio above by $R^{2/5}\exp(O(\sqrt{\log R}))$. Gir\~ao, Hurley, Illingworth and Michel~\cite[discussion after Lemma 2.19]{2310.18202} asked about constructions beyond distance of order $n^{-1/2}$.

Here the lower bounds refine the partition argument of~\cite{2612.07047}. By using a stationary walk, we can work with a lower degree bound alone. Grouping vertices according to dyadic ranges of conditional averages lets us charge each refinement to a constant increment in relative entropy. The upper bounds use the quantitative packing in~\cite[Theorem~1.5]{pnp-P000076}. Its discrete Gaussian argument adapts the subspace comparison of Hunter, Kwan, Sauermann and Sawhney~\cite{2510.12933}.
\subsection{Consequences for sparse removal}

Conlon, Fox, Sudakov and Zhao~\cite[Corollary 1.3]{2004.10180} showed that $P_5(G)=o(n^2)$ implies $\tau(G)=o(n^{3/2})$. Their Proposition 1.5 gives examples with $o(n^{2.442})$ pentagons and $\tau(G)=\Omega(n^{3/2})$. Both powers in their corollary are sharp in the following sense.

\begin{corollary}\label{cor:removal}
For each fixed $a>0$, the minimum number of simple pentagons in an $n$-vertex graph with $\tau(G)\ge a n^{3/2}$ lies between
\[
 n^2 \exp(c_a\ls n)
 \quad\text{and}\quad
 n^2 \exp\!\big(C_a(\log n)^{5/6}\big)
\]
for sufficiently large $n$. In particular the conclusion of Corollary~1.3 of~\cite{2004.10180} holds under $P_5(G)=O(n^2)$ but fails under $P_5(G)=o(n^{2+\gamma})$ for every fixed $\gamma>0$.
Conversely, there are graphs with $o(n^2)$ pentagons and $\tau(G)\ge n^{3/2}\exp(-O((\log n)^{5/6}))$.
\end{corollary}
\begin{proof}
For the first part use Theorem~\ref{thm:graph} with $\varepsilon=a/\sqrt n$ for the lower bound and $\varepsilon=\max(1,a)/\sqrt n$ for the upper bound. For the converse, the proof of the upper bound with $\varepsilon=1/\sqrt n$ gives a family of at least $n^{3/2}$ edge-disjoint triangles. Retain only their edges. Keep each triangle independently with probability $p=\exp(-2C(\log n)^{5/6})$ with $C$ larger than the constant in that upper bound. With probability tending to one at least $pn^{3/2}/2$ triangles survive, by the variance bound for a binomial random variable. Each pentagon survives with probability at most $p$, so the expected count is $o(n^2)$. Markov's inequality proves the assertion.
\end{proof}

The argument also gives a quantitative estimate slightly below the scale $n^{3/2}$.

\begin{corollary}\label{cor:uniform}
If $\tau(G)\ge\varepsilon n^2$ and $V=\min(\varepsilon n,1/\varepsilon)$ is sufficiently large, then
\[
 P_5(G)+n^2\ge\varepsilon^6 n^5\exp(c\ls V).
\]
In particular, if $P_5(G)=O(n^2)$ then $\tau(G)\le n^{3/2}\exp(-c'\ls n)$ for all sufficiently large $n$.
\end{corollary}

\section{An entropy estimate for triangle decompositions}

Consider a finite graph $G$ of positive minimum degree whose edges are partitioned into triangles. Write $D_x$ for its degrees, $K$ for the transition matrix of simple random walk and $\pi(x)=D_x/\sum_y D_y$ for the stationary distribution given by the degrees. All averages on vertices and pairs below use $\pi$ and $\pi^2$, respectively. Define
\[
 W(x,y)=\frac{K(x,y)}{\pi(y)},\quad
 Q(x,z)=\frac{K^2(x,z)}{\pi(z)}
       =\E_y W(x,y)W(y,z),
\]
\[
 h=\operatorname{tr}(K^5)=\E_{x,y,z} W(x,y)Q(x,z)Q(y,z).
\]
The two kernels are symmetric, nonnegative and have row averages one. For $U\subseteq V(G)$ put $\mu(U,U)=\E_{x,y}W(x,y)\ind_U(x)\ind_U(y)$.

\begin{lemma}\label{lem:entropy}
Suppose $T\ge2$, $\xi\ge0$, and for every set $E$ of ordered pairs of vertices,
\begin{equation}\label{eq:tail}
 \E Q\ind_E\le T^{1/3}\pi^2(E)^{1/3}+\xi .
\end{equation}
Then
\[
 \ls\big(1/(h+\xi)\big)\le C\log T .
\]
\end{lemma}

\begin{proof}
We adapt Proposition~4 and Lemma~5 of~\cite{2612.07047}. Let $\tower(0)=1$ and $\tower(j+1)=2^{\tower(j)}$. We may suppose throughout that $h+\xi<1/\tower(\lceil C\log T\rceil)$ for a sufficiently large absolute $C$. We obtain a contradiction.

\paragraph{Approximating $W$.}
Use the cut norm $\|J\|_\square=\sup_{|f|,|g|\le1}|\E J(x,y)f(x)g(y)|$. For $0<\delta<1$, if $\xi\le c_0\delta^2$ with $c_0$ small enough, any partition into $M_0$ parts has a refinement into at most
\begin{equation}\label{eq:weak}
 M_0\exp\big((C_0 T/\delta)^{C_0}\big)
\end{equation}
parts such that the block average $W'$ has $\|W-W'\|_\square\le\delta$.

Here are details of the weak regularity argument, following~\cite[Appendix]{2612.07047}. Set $\beta=\delta^2/16$. Truncate $Q$ at $B_0=T(8/\beta)^3$. Since $\E Q=1$, Markov's inequality and~\eqref{eq:tail} give an $L^1$ error at most $\beta/4$ for $c_0$ small enough. For the truncated kernel, refine the given partition until its block average has cut error at most $\beta/2$. At every failure we may choose test functions taking values $\pm1$, by linearity separately in each. Refining by their two sign sets multiplies the part count by at most four and increases the squared $L^2$ norm of the block average by at least $\beta^2/4$ by orthogonality and Cauchy--Schwarz. This norm squared is at most $B_0^2$, giving~\eqref{eq:weak}. Conditional averaging contracts the $L^1$ norm. Hence for the resulting averaging projection $\Pi$ on vertex functions,
$\|Q-\Pi Q\Pi\|_\square\le\beta$, viewing kernels also as operators on $L^2(\pi)$.
For $|g|\le1$ and $r=g-\Pi g$,
\[
 \|Wr\|_2^2=\langle r,(Q-\Pi Q\Pi)r\rangle\le4\beta.
\]
Splitting $W-\Pi W\Pi=W(I-\Pi)+(I-\Pi)W\Pi$ now gives cut norm at most $4\sqrt\beta=\delta$.

\paragraph{Choosing the scales.}
Set $B=10^{12}T$ and $J=\min(Q,B)$. We have $\E(Q-J)\le 10^{-4}+\xi$ by~\eqref{eq:tail}. Start with the trivial partition $\mathcal P_0$. If $\mathcal P_i$ has $M_i$ parts, define
\[
 N_i=(3+\lceil\log_2(64B)\rceil)^{M_i},
 \qquad \delta_i=\frac{10^{-12}}{N_i B^2}.
\]
Use~\eqref{eq:weak} with $\delta_i$ to form $\mathcal P_{i+1}$. Do this for $\ell=\lceil10^6(1+\log B)\rceil$ steps. All numbers $M_i,N_i,\delta_i^{-1}$ are at most $\tower(\lceil C_1\log T\rceil)$ for an absolute $C_1$. Indeed, starting with $M_0=1$, each step takes at most a fixed number of exponentials of the maximum of $M_i,T$ and a large absolute constant. Thus by taking $C$ large enough in the initial supposition, $\xi\le c_0\delta_i^2$ holds at every step and $hN_i\le10^{-12}$ throughout.

Let $J_i(x,z)$ average $J(\cdot,z)$ over the part of $\mathcal P_i$ containing $x$. The quantities $\E J_i\log J_i$, with $0\log0=0$, lie between $-1/e$ and $\log B$ and are nondecreasing. At some step the increment satisfies
\begin{equation}\label{eq:ent}
 \E\big[J_{i+1}\log(J_{i+1}/J_i)-J_{i+1}+J_i\big]\le10^{-6}.
\end{equation}
Indeed the expectation is exactly the increment by conditional averaging. Where $J_i=0$, both values vanish and the integrand is defined to be zero.

\paragraph{Classifying the roots.}
Write $N=N_i$. Group roots $z$ into classes $T'$ according to the following data on each coarse part of $\mathcal P_i$. Record whether $J_i(\cdot,z)<1/64$ or which dyadic interval $[a,2a)$ contains it, starting at $a=1/64$. There are at most $N$ classes. For one class omit all coarse parts with the first symbol. On each remaining coarse part, keep a fine part $U$ of $\mathcal P_{i+1}$ if at least two thirds of the conditional mass of roots $z\in T'$ have $J_{i+1}(U,z)\ge a/2$. Call the union of the kept parts $D_{T'}$.

The lost $J$-mass on the omitted coarse parts is at most $1/64$. If a fine part is discarded inside a remaining coarse part, then $J_{i+1}(U,z)<J_i(U,z)/2$ for at least one third of the roots in its class by mass. On these pairs the integrand in~\eqref{eq:ent} is at least $a/8$, since $s\log s-s+1\ge 1/8$ for $0\le s\le 1/2$. Thus the integral of the entropy increment over $U\times T'$ is at least $a\pi(U)\pi(T')/24$. The $J$-mass of that rectangle equals its $J_{i+1}$-mass. The portion with $J_{i+1}<4a$ contributes at most $4a\pi(U)\pi(T')$, hence at most $96$ times the entropy increment. The remaining portion has $J_{i+1}/J_i\ge2$ and contributes at most eight times the entropy increment since $s\log s-s+1\ge s/8$ for $s\ge2$. Summing these disjoint rectangles gives
\begin{equation}\label{eq:lost}
 \E_{x,z} Q(x,z)\ind_{\{x\notin D_{T'(z)}\}}
 \le 10^{-4}+\xi+1/64+104\cdot10^{-6}<1/20 .
\end{equation}

\paragraph{A contradiction from the triangles.}
Choose a designated triangle uniformly and order it uniformly as $(X,Y,U)$. From $U$ take one random walk step to $Z$. The law of $(X,Y)$ has density $W$ with respect to $\pi^2$. Both $(X,Z)$ and $(Y,Z)$ have density $Q$. By~\eqref{eq:lost} the event $X,Y\in D_{T'(Z)}$ has probability at least $9/10$.

For any class $T'$ and any two of its kept fine parts $U_1,U_2$, at least one third of its roots by mass satisfy $J_{i+1}(U_j,z)\ge1/128$ for both $j$. Write $W'$ for the fine block average. It is nonnegative, and has exactly the $W$-mass of each fine rectangle. Consequently,
\[
 \frac{\mu(D_{T'},D_{T'})}{3\cdot128^2}
 \le \E_{z\mid T'}\E_{x,y} W'(x,y)J(x,z)J(y,z)
 \le \E_{z\mid T'}\E_{x,y} W(x,y)Q(x,z)Q(y,z)+B^2\delta_i.
\]
Discard the classes of mass less than $1/(100N)$, with total mass at most $1/100$. Summing over the others bounds the event probability above by
\[
 1/100+3\cdot128^2(100Nh+NB^2\delta_i)<1/10.
\]
This contradiction proves the lemma.
\end{proof}
\section{Lower bounds for simple and loose pentagons}

We use the same initial reduction in both settings. For the triple system start with all $m$ triples. In the graph setting, a maximal packing of edge-disjoint triangles has at least $\varepsilon n^2/3$ members, since deleting its edges makes the graph triangle-free. Take $m=\lceil\varepsilon n^2/3\rceil$ of them as triples. Denote by $P$ the original number of loose pentagons in the first setting and simple pentagons in the second. In either setting the loose pentagons of any subsystem number at most $P$, since each projects to a distinct simple pentagon on the five intersection vertices.

Use the parameters
\[
 d=6m/n,\qquad \alpha=d^2/n,\qquad R_0=n/d,\qquad T=2+nP/d^6 .
\]
Repeatedly delete any vertex incident with fewer than $m/(2n)$ remaining triples, together with the triples containing it. At least $m/2$ triples survive. Form their shadow graph, whose edges are the pairs in the surviving triples, partitioned into designated triangles by linearity. Let $D_x$ denote the resulting degrees and $D=\sum_x D_x$. We have $nd/2\le D\le nd$ and every positive $D_x$ is at least $d/6$. For sums over the original $n$ vertices keep the deleted vertices as isolates. Use $K,\pi,W,Q,h$ from Lemma~\ref{lem:entropy} on the positive-degree vertices only, with $\pi(x)=D_x/D$.

\subsection{A bound on the two-step kernel}

Write $b(x,z)$ for the number of common neighbors of $x,z$ in the shadow, including $b(x,x)=D_x$. On the support of $\pi^2$,
\[
 Q(x,z)=\frac{D}{D_xD_z}\sum_{y\in N(x)\cap N(z)}\frac1{D_y}.
\]
If $0\le b_0\le b$, set $Q_0=Q b_0/b$, with $0/0=0$. For $p\in\{1,3/2,2\}$,
\begin{equation}\label{eq:compare}
 \E Q_0^p\ll \frac1{n^2}\sum_{x,z}\left(\frac{b_0(x,z)}{\alpha}\right)^p .
\end{equation}
Indeed, using the lower bound on $D_y$, the coefficient of $b_0(x,z)^p$ is at most $(6/d)^p D^{p-2}(D_xD_z)^{1-p}\ll n^{-2}\alpha^{-p}$.

We recall the rooted auxiliary graphs of Zhang et al.~\cite[Section 2.1]{2612.07047}. For an edge $yz$ let $f(y,z)$ be the third vertex of its designated triangle. At each fixed $y$ this map exchanges matched pairs of neighbors. For a root $x$ take all edges $yz$ with $f(y,z)\in N(x)$. The degree of $y$ in this graph is $b(x,y)$. Delete $x$, then repeatedly delete vertices of degree less than $64$. Let $J_x$ be the resulting graph and let $k(x,y)$ be the degree of $y$ in it, zero for deleted vertices. We have
\begin{align}
 \sum_{x,y}(b(x,y)-k(x,y))&\le 2nd+128n^2, \label{eq:discard}\\
 \sum_x \operatorname{hom}(P_4,J_x)&\le 40P,\label{eq:root}
\end{align}
where $P_4$ is the path on four vertices. The first inequality counts twice the number of removed edges. The second is Lemma~3 of~\cite{2612.07047}.

For completeness, fix a directed middle edge $(y,z)$ in $J_x$. The four vertices $x,y,z,f(y,z)$ are distinct. For $u$ adjacent to $y$ in $J_x$ put $a=f(u,y)$ and $a'=f(x,a)$. The vertices $u,a,a'$ are distinct by linearity and each is an injective function of $u$. Hence at most $12$ choices hit the initial four vertices. Once an admissible $u$ has been chosen, do the same at $z$ using a neighbor $v$, obtaining $c=f(z,v)$ and $c'=f(x,c)$. At most $21$ choices hit the seven vertices already used. At least one quarter of all pairs $(u,v)$ therefore give a loose pentagon with cyclic intersection vertices $(x,a,y,z,c)$ and remaining vertices $(a',u,f(y,z),v,c')$. Each loose pentagon can be obtained in at most ten ways, proving~\eqref{eq:root}.

Summing over directed edges $(y,z)$ of $J_x$ and writing $k_y=k(x,y)$, Cauchy--Schwarz gives
\[
 \left(\sum_y k_y^{3/2}\right)^2
 =\left(\sum_{(y,z)}\sqrt{k_y k_z}\,k_z^{-1/2}\right)^2
 \le n\operatorname{hom}(P_4,J_x).
\]
A second application over $x$ gives $\sum_{x,y} k(x,y)^{3/2}\le n\sqrt{40P}$. Apply~\eqref{eq:compare} with $b_0=k$ and $p=3/2$, and with $b_0=b-k$ and $p=1$. Using~\eqref{eq:discard} and $d\le n$ yields
\[
 \E(Qk/b)^{3/2}\ll\sqrt T,\qquad \E(Q-Qk/b)\ll 1/\alpha .
\]
Thus, for any set $E$ of ordered pairs of mass $t=\pi^2(E)$, H\"older's inequality gives
\begin{equation}\label{eq:weak-tail}
 \E Q\ind_E\ll (Tt)^{1/3}+1/\alpha .
\end{equation}

\subsection{Linear triple systems}

A closed five-walk contributes the product of its five transition probabilities to $h$. The walks tracing a loose pentagon contribute in total at most $10P(6/d)^5$. Every other walk has at least two forced steps, up to choosing a rotation and a bounded number of positions. Here are the possibilities.

\begin{itemize}
\item If a vertex repeats among the first five positions, the later occurrence and the final return are forced.
\item If a designated third vertex of an edge occurs among the five distinct walk vertices, start with that edge. The step to its third vertex and the final return are forced.
\item Otherwise two edges must have the same designated third vertex. They cannot be consecutive by linearity. Rotate so that the edges are $x_0x_1$ and $x_2x_3$. Then $x_3=f(x_2,f(x_0,x_1))$ and the final return are forced.
\end{itemize}

There are at most $n$ starting vertices, each forced transition has probability at most $6/d$ and for each free step the outgoing probabilities sum to one. Consequently
\[
 h\ll P/d^5+n/d^2\ll T/R_0+1/\alpha .
\]
By~\eqref{eq:weak-tail}, Lemma~\ref{lem:entropy} applies with parameters $C T$ and $\xi=C/\alpha$ for an absolute $C$. Write $U=\min(R_0,\alpha)$. If $T<\sqrt U$ then $h+\xi\ll U^{-1/2}$, and hence $\ls U\ll\log T$. This last bound holds immediately when $T\ge\sqrt U$. Since $R_0=R/6$, $\alpha=36S$ and $T=2+P n^7/(6^6m^6)$, this proves the lower bound of Theorem~\ref{thm:triple}.

\subsection{Graphs at the sparse threshold}

Suppose $n\ge a\varepsilon^{-2}$, so $d\asymp\varepsilon n$ and $\alpha\ge 4a$. We need an estimate without the additive error in~\eqref{eq:weak-tail}. Each simple quadrilateral of the shadow extends to a simple pentagon by replacing one edge by the path through its designated third vertex outside the quadrilateral. Such an edge exists since at most one designated triangle lies entirely on the four vertices. A given pentagon has at most five preimages, obtained by deleting one vertex and joining its neighbors.

Let $A$ denote the adjacency matrix of the shadow and put $B_4=\operatorname{tr}(A^4)=\sum_{x,z} b(x,z)^2$. Separating simple four-cycles and repeated-vertex walks gives
\[
 B_4\le 40P+2\sum_x D_x^2
 =40P+2\sum_{x,z}b(x,z)\le 40P+2n\sqrt{B_4}.
\]
It follows that $B_4\ll P+n^2\ll_a T n^2\alpha^3$. By~\eqref{eq:compare} with $b_0=b$ and $p=2$, we have $\E Q^2\ll_a T\alpha$. In particular, $\E Q\ind_E\ll_a\sqrt{T\alpha t}$. Combining with~\eqref{eq:weak-tail} and using $\min(1/\alpha,\sqrt{T\alpha t})\le (Tt)^{1/3}$ gives
\[
 \E Q\ind_E\ll_a(Tt)^{1/3}.
\]

Every closed five-walk with a repeated vertex is a triangle with a two-step excursion, up to rotation. The total transition weight of excursions at $x$ is $K^2(x,x)\le6/d$. By Cauchy--Schwarz applied to the eigenvalues,
\[
 \operatorname{tr}(A^3)\le\sqrt{\operatorname{tr}(A^2)B_4}
 \ll_a\sqrt T\,d^{7/2}.
\]
Weighting the simple pentagons and the remaining walks separately, we obtain
\[
 h\ll P/d^5+d^{-4}\operatorname{tr}(A^3)
 \ll_a T/R_0+\sqrt{T/R_0},
\]
using $d/R_0=\alpha\ge4a$. If $T<\sqrt{R_0}$ then $h\ll_a R_0^{-1/4}$. Apply Lemma~\ref{lem:entropy} with $C_aT$ and $\xi=0$ to get $\ls R_0\ll_a\log T$. Again the same conclusion is immediate for larger $T$. Since $R_0\asymp 1/\varepsilon$, this proves the lower bound of Theorem~\ref{thm:graph}.
\begin{proof}[Proof of Corollary~\ref{cor:uniform}]
For $\alpha\ge1$ the previous graph argument applies with absolute constants throughout, since its only use of $a$ is to bound $\alpha$ below. For $\alpha<1$, replace $T$ by $T_*=2+n(P+n^2)/d^6$. The estimate $B_4\ll P+n^2$ gives $\E Q^2\ll T_*\alpha\le T_*$. Consequently $\E Q\ind_E\le\min(1,O(\sqrt{T_*t}))\ll(T_*t)^{1/3}$. The trace calculation gives $h\ll T_*/R_0+\sqrt{T_*/d}$. If $T_*<\sqrt{\min(R_0,d)}$ then $h\ll\min(R_0,d)^{-1/4}$. Applying Lemma~\ref{lem:entropy} or using the opposite inequality for $T_*$ gives $\ls(\min(R_0,d))\ll\log T_*$ as required.

For the last assertion, when $P_5(G)=O(n^2)$, Theorem~\ref{thm:graph} gives $\tau(G)<n^{3/2}$ for large $n$. If $\tau(G)<n^{4/3}$ the claimed bound already holds. Otherwise put $\varepsilon=\tau(G)/n^2$. Then $V\ge n^{1/3}$, so the first assertion gives $\tau(G)^6\ll n^9\exp(-c\ls(n^{1/3}))$. This proves the claim after reducing the constant.
\end{proof}

\section{From packing to supersaturation examples}\label{quant:lift}

We isolate the construction input used here. It concerns all closed walks, including those that do not give simple pentagons. An upper bound on this larger count is stable under projecting the examples we will build.

\begin{proposition}[Clique packing with few closed five-walks]\label{prop:construction}
Fix $r\ge3$. For every sufficiently large integer $L$ there is a graph $H$ on $N$ vertices with its edges partitioned into $m_0$ transversal $r$-cliques in $r$ parts, with
\begin{equation}\label{eq:parameters}
 N=2^{256L^6+O_r(L^5)},\qquad
 m_0=2^{384L^6+O_r(L^5)},\qquad
 w_5(H)\le2^{512L^6+O_r(L^5)}.
\end{equation}
Here $w_5$ counts rooted, oriented closed five-walks.
\end{proposition}
\begin{proof}
Apply the clique packing theorem~\cite[Theorem~1.5]{pnp-P000076} with $z=2^{128L^6}$. We use the full graph here. The proof for odd cycles in~\cite[Section~3]{pnp-P000076} uses only edges between cyclically consecutive parts.
\end{proof}
We first take $r=3$. A suitable system of transversal triples will let us increase the order while preserving linearity.
\subsection{Passing to arbitrary sizes}

Use $R=n^2/m$ for Theorem~\ref{thm:triple} and $R=1/\varepsilon$ for Theorem~\ref{thm:graph}. We have $R^2\le n$. Take $A$ large enough to cover the absolute constants in~\eqref{eq:parameters}, and choose $L$ maximal with
\[
 128L^6+3A L^5+2\le\log_2 R .
\]
Then $\log_2 R=128L^6+O(L^5)$, $m_0/N^2\ge4/R$ and $N\le R^2$. Put $s=\lfloor n/N\rfloor\ge n/(2N)$.

Following the blow-up in~\cite[Proposition 1.2]{2501.15861}, replace each vertex by $s$ clones indexed by $\Z/s\Z$. On the clones of each designated triangle use every triple whose three indices sum to zero. Any pair in a triple uniquely determines the third vertex, so the resulting triple system is linear with
\[
 m_0 s^2\ge m_0n^2/(4N^2)\ge n^2/R
\]
triples. Pad with isolates to reach $n$ vertices and discard surplus triples if an exact count is required. For the graph application take the full shadow before discarding triples. Its edge-disjoint designated triangles force $\tau(G)\ge n^2/R$.

The full shadow has $w_5(H)s^5$ closed five-walks by projection. This bounds the number of simple pentagons and thus also the number of loose pentagons, even after discarding triples. Finally
\[
 w_5(H)s^5\le n^5\,2^{-768 L^6+O(L^5)}
 \le \frac{n^5}{R^6}\exp\!\big(O((\log R)^{5/6})\big).
\]
This proves the stated upper bounds for $R^2\le n$. To extend the graph bound to $n\ge a\varepsilon^{-2}$, use the same result with $\varepsilon'=\max(\varepsilon,n^{-1/2})$. Since $\varepsilon\le\varepsilon'\le\max(1,a^{-1/2})\varepsilon$, this only changes the constant in the exponent.

\section{Linear systems of arbitrary uniformity}

The estimates extend beyond triples. For $r\ge3$ let $F_r(n,m)$ count the minimum number of loose pentagons in an $n$-vertex linear $r$-graph with $m$ edges. Each pentagon consists of five edges with five distinct cyclic intersections, and no other intersections. For the corresponding minimum over all $r$-graphs, see~\cite[Theorem~3.2]{pnp-P000078}.

\begin{theorem}\label{allr}
For each fixed $r\ge3$, the bounds in Theorem~\ref{thm:triple} hold with $F_r(n,m)$ in place of $F(n,m)$ and constants depending on $r$.
\end{theorem}
\begin{proof}
For the lower bound keep a crossing subgraph in a partition into $r$ parts with at least $r!m/r^r$ edges by averaging. Retain the first three vertices of every edge in part order. This is a linear triple system with no repeated triple. Remember the original edge $E(y,z)$ of each pair in its shadow. Use the preceding lower bound argument on this triple system, with the reduced edge count in the definitions of the parameters, but take $P$ to count loose pentagons of the original $r$-graph. The reduction changes $R,S$ by bounded factors only. We verify the two estimates involving $P$.

In~\eqref{eq:root}, raise the minimum degree cutoff from $64$ to $100r^2$. This changes only the constant in~\eqref{eq:discard}. For the central edge $yz$ of $J_x$, $x$ is outside $E(y,z)$ since it belongs to the first three parts and differs from $y,z,f(y,z)$. In the notation of the rooted count, choose $u$ so that $E(y,a)$ avoids $x$ and meets $E(y,z)$ only in $y$, and $E(x,a)$ avoids all of $E(y,z)$. There are at most $4r+2$ forbidden choices. Indeed $u\mapsto a$ is injective, a fixed edge through $y$ in the first family occurs at most twice as $u$ varies, and a fixed edge of the second family through $x$ can occur for at most two choices, since it contains only two vertices of the first three parts other than $x$. By linearity any specified vertex other than the fixed root forbids at most one edge through that root. The chosen two edges meet exactly in $a$ by linearity. For the final choice at $z$ require $E(z,c)$ to avoid all previously used vertices except $z$ and $E(x,c)$ to avoid all except $x$. At most $12r+2$ choices are excluded by the same bounded multiplicity argument. Hence at least a quarter of pairs still give loose pentagons, and each pentagon has at most ten descriptions. This proves~\eqref{eq:root} with the indicated convention for $P$.

For the trace bound, the repeated-vertex and designated-third-vertex cases stay unchanged. If two nonconsecutive edges meet at an extra vertex outside the first three parts, rotate the walk to put these edges at $x_0x_1$ and $x_2x_3$. There are at most $r$ choices for that vertex in $E(x_0,x_1)$, and by linearity it and $x_2$ determine the original edge containing $x_3$, leaving at most $r$ choices for $x_3$. Together with the final return this gives the same two forced steps up to a bounded factor. Consecutive distinct edges cannot meet again by linearity. These are all additional degeneracies. The proof of the lower bound now applies.

For the upper bound take the $r$-clique version of Proposition~\ref{prop:construction}. We check the choice of scale because $r$ distinct directions will be needed. The two error terms in the first two estimates of~\eqref{eq:parameters} are bounded in absolute value by $AL^5$ for some $A=A(r)$.

Take $L$ maximal with $128L^6+3AL^5+4\le\log_2 R$ for sufficiently large $A=A(r)$. Then $m_0/N^2\ge16/R$ and $n/N\ge R^2/N\to\infty$. Choose a power of two $s$ with $n/(2N)<s\le n/N$, and replace each vertex by $s$ clones. For a designated clique index its vertices by $r$ distinct $\lambda\in\mathbb F_s$ and use all clone lists $(a+\lambda b)_\lambda$ for $a,b\in\mathbb F_s$. Two clone indices determine the list, so the resulting $r$-graph is linear and has at least $m$ edges. Pad with isolates and discard surplus edges to reach exactly $n$ vertices and $m$ edges. As before, the five intersection vertices of a loose pentagon determine its edges, and their projections give a closed five-walk of the base. The bound $w_5(H)s^5$ gives the result.
\end{proof}

\section{Distance from clique-free graphs}

\begin{corollary}
Fix $r\ge3$. Consider the graphs on $n$ vertices requiring at least $\varepsilon n^2$ edge deletions to destroy all $r$-cliques. If $\varepsilon>0$ is sufficiently small and $n\ge\varepsilon^{-2}$, the minimum of $t_5(G)$ over these graphs lies between
\[
 (2\varepsilon)^6
 \quad\text{and}\quad
 \varepsilon^6\exp\!\big(O_r((\log(1/\varepsilon))^{5/6})\big).
\]
For simple unlabelled pentagons the upper bound is unchanged after normalizing by $n^5$. A lower bound for the normalized minimum is $\varepsilon^6\exp(c_r\log^*(1/\varepsilon))$ for some $c_r>0$.
\end{corollary}
\begin{proof}
Destroying all triangles destroys every $r$-clique. This gives both lower bounds from the asymmetric removal inequality~\cite[Theorem~9.1]{pnp-P000076}, applied with $u=3$ and $b=5$, and Theorem~\ref{thm:graph}. For the upper bound use the final construction for linear $r$-graphs in the proof of Theorem~\ref{allr} with $m=\lceil\varepsilon n^2\rceil$, or directly take $R=1/\varepsilon$ in that argument. The shadow has at least $\varepsilon n^2$ edge-disjoint $r$-cliques, since each hyperedge gives one and the hypergraph is linear. The closed five-walk bound follows before discarding any surplus hyperedges, by the same projection from the shadow to the base. This also bounds the number of simple pentagons.
\end{proof}

\section{A logarithmic upper bound}\label{sec:upper}

Write $\operatorname{ex}_r(n,g)$ for the maximum number of edges in an $n$-vertex $r$-graph of Berge girth at least $g$. A Berge cycle of length $j\ge2$ consists of distinct vertices $v_i$ and distinct edges $E_i$ with $v_i,v_{i+1}\in E_i$ cyclically. Its absence at length two is linearity. We now exclude all cycles through length five and obtain a larger gain than the general partition argument provides.

\begin{theorem}\label{thm:upper}
Every $n$-vertex $3$-uniform hypergraph of Berge girth at least six has
\[
 O\left(\frac{n^{3/2}}{(\log n)^{1/8}}\right)
\]
edges.
\end{theorem}

A five-step walk in the shadow graph has very little chance of returning to its starting vertex. The triangles force a larger return probability when we ask only that its endpoints lie in the same part of a partition, with appropriate normalization by the part masses. The discrepancy reveals a function with large variation inside the parts that persists after one step of the walk. We use that function to split a part. Tracking the information that a vertex reveals about the part of its neighbor bounds the total entropy of these splits.

\subsection*{Reduction to a random walk}

Let $m$ denote the number of triples and put $d=m/n$. We may assume
$d\ge \sqrt n/\log n$. At each vertex split the incident triples into
as few groups of size at most $\lceil 3d\rceil$ as possible, giving
each group a separate copy of the vertex. This produces at most
$n+3m/\lceil 3d\rceil\le 2n$ vertices. A Berge cycle
of length $k$ after splitting would project to a closed trail of length
$2k$ in the original incidence graph, which would contain a cycle of
length at most $2k$. Thus the girth condition persists. Repeatedly delete
vertices incident to fewer than $d/4$ remaining triples, together with
those triples. At least $m/2$ triples remain and all degrees are now
between $d/4$ and $4d$. In particular the number $N$ of remaining
vertices satisfies $N\asymp n$.

Let $G$ be the shadow graph on these $N$ vertices, with two vertices
adjacent if they lie in a common triple. Linearity makes its edges a
disjoint union of triangles. The graph contains neither a $4$-cycle nor
a $5$-cycle. Indeed, on a simple cycle of either length, two edges from
one triple must be consecutive. Replacing every such pair by its chord
would give a Berge cycle of length between two and five. Here we also
allow the case where no replacement is needed.

Write $p=d/\sqrt N$ and let $K$ be the simple random walk matrix of
$G$. It is self-adjoint on $L^2(\pi)$, where
$\pi(x)=\deg_G(x)/\sum_z\deg_G(z)\asymp 1/N$.
All integrals and norms of functions on the vertex set are taken
with respect to $\pi$. Constants in $\ll,\gg,\asymp$ are absolute.
Since any two different vertices have at most one common neighbor,
$d\ll\sqrt N$ by counting paths of length two. Consequently
$1/\log N\ll p\ll 1$. We have
\begin{equation}\label{eq:upwalk}
 K^2(x,y)\ll d^{-2}\quad(x\ne y),\qquad
 K^2(x,x)\ll d^{-1},\qquad
 \operatorname{tr}(K^4)\ll p^{-2},\qquad
 \operatorname{tr}(K^5)\ll p^{-3}N^{-1/2}.
\end{equation}
The first two bounds follow by counting common neighbors. Summing
$K^2(x,y)K^2(y,x)$ and using the row sums gives the third. For the
fourth, every closed walk of length five consists of a triangle with a
two-step excursion from one vertex, since there is no simple pentagon.
Every edge belongs to a unique triangle by the common-neighbor bound.
Thus there are $O(Nd^2)$ such walks, each of weight $O(d^{-5})$.

\subsection*{A lower bound from the triangles}

For a partition $\mathcal P$ of the vertices, write $P$ for conditional expectation on its parts. Thus $Pv$ is constant on each part, with value the $\pi$-average of $v$ there. All parts $U$ will have mass
$u=\pi(U)\ge N^{-1/2}$. Put
\[
 f_U=\frac{K\mathbf 1_U}{u},\qquad
 \phi_U=\int f_U\log f_U,\qquad L=\log(C_0/p^2),
\]
with $0\log 0=0$ and $C_0$ a sufficiently large absolute constant so
that $L\ge1$. The function $f_U$ has integral one. By Jensen's inequality
and~\eqref{eq:upwalk},
\[
 0\le\phi_U\le\log\int f_U^2,\qquad
 \int f_U^2=\frac{\langle\mathbf 1_U,K^2\mathbf 1_U\rangle}{u^2}
 \ll p^{-2}+\frac{1}{du}\ll p^{-2}.
\]
In particular $\phi_U\le L$ for our choice of $C_0$.
Call a part active if $u\ge N^{-1/4}$. Write $A$ for the union of the
active parts, $a=\pi(A)$, $M$ for multiplication by $\mathbf 1_A$,
and $D=M(I-P)$. The two projections $M$ and $P$ commute, so $D$ is
also an orthogonal projection. Define
\[
 \Psi=\sum_{U\ {\rm active}}u(L-\phi_U),\qquad
 H=\sum_{U\in\mathcal P}u\log(1/u).
\]
In particular $0\le\Psi\le L$.

\begin{lemma}\label{lem:uptrace}
If $a\ge 1/2$, then $s=\|KD\|_{2\to2}\gg p^4 e^\Psi$.
\end{lemma}

\begin{proof}
Let $(X,Y,Z)$ be sampled by choosing one of the remaining triples
uniformly and ordering it uniformly. Every ordered pair of distinct
coordinates has law $\pi(x)K(x,y)$. For one part $U$, abbreviate
$f=f_U$ and $h=Kf$. Under the probability measure $\nu$ obtained by
weighting this triple by $f(X)$, the marginals of $Y$ and $Z$ both
have density $h$ with respect to $\pi$. Hence
\[
 \langle h,Kh\rangle
 =\mathbb E[h(Y)h(Z)]
 \ge \mathbb E_\nu\frac{h(Y)h(Z)}{f(X)}
 \ge \exp\left(2\int h\log h-\phi_U\right)
 \ge e^{-\phi_U}.
\]
The first inequality drops the terms with $f(X)=0$, and the next
uses Jensen's inequality. The quotient is positive $\nu$-almost surely.
Taking the trace using the normalized indicators of active parts gives
\[
 \operatorname{tr}(MPK^5)
 =\sum_{U\ {\rm active}}u\langle K f_U,K^2 f_U\rangle
 \ge a\exp(-L+\Psi/a)\gg p^2 e^\Psi .
\]
On the other hand $MP=M-D$. The diagonal of $K^5$ is nonnegative,
and $K^4$ is positive semidefinite, so
\[
 \operatorname{tr}(MPK^5)\le
 \operatorname{tr}(K^5)+\|DK\|_{2\to2}\operatorname{tr}(K^4).
\]
Now $\|DK\|_{2\to2}=s$ and $\operatorname{tr}(K^5)=o(p^2)$
by~\eqref{eq:upwalk}. This proves the lemma.
\end{proof}

\subsection*{Refining the partition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}

\foreach \x in {0,5.9}{
\fill[pale,rounded corners] (\x,0) rectangle ++(2.26,1.85);
\fill[mist,rounded corners] (\x+2.42,0) rectangle ++(1.04,1.85);
\foreach \y in {.39,.92,1.46}{\foreach \d in {.56,1.69,2.94}{
 \fill[slate] (\x+\d,\y) circle(1.75pt);}}}
\draw[accent,dashed] (7.03,0)--(7.03,1.85);
\draw[main,->] (3.79,.93)--(5.56,.93);
\foreach \x in {0,5.9}{
\draw[main,->] (\x+.56,1.46)to[bend left=26](\x+1.69,.39);
\fill[teal] (\x+.56,1.46)circle(3pt);
\fill[teal] (\x+1.69,.39)circle(3pt);}
\node[tag] at (1.73,-.4){one cell contains both endpoints};
\node[tag] at (7.63,-.4){the split separates them};

\end{tikzpicture}
\caption{The arrow inside a cell represents the endpoints of a walk. A refinement can distinguish these endpoints while the vertex set and transition probabilities remain unchanged. The argument must also track the change in the masses used to normalize the return count.}
\end{figure}

We will compare two entropy increments when splitting a single part.
For $0<q<1$ and $0\le b\le1$ write
\[
 J(b,q)= b\log(b/q)+(1-b)\log((1-b)/(1-q)),\qquad
 h(q)=q\log(1/q)+(1-q)\log(1/(1-q)).
\]
Here $J$ is binary relative entropy and $h$ is binary entropy. We need the elementary bound
\begin{equation}\label{eq:upbinary}
 J(b,q)\gg \log(e/q)\frac{(b-q)^2}{b+\sqrt q}.
\end{equation}
Indeed $J(b,q)\ge(\sqrt b-\sqrt q)^2\ge (b-q)^2/(2(b+q))$
by applying $x\log(x/y)-x+y\ge(\sqrt x-\sqrt y)^2$
to both outcomes. This suffices if $q\ge e^{-8}$, and also if
$b\le q^{3/4}$ since then
$(b+\sqrt q)/(b+q)\ge q^{-1/4}/2\gg \log(e/q)$.
Otherwise $J(b,q)\ge b\log(b/q)-b\gg b\log(e/q)$, which
implies~\eqref{eq:upbinary} as $b>q$.

\begin{lemma}\label{lem:upgain}
For $N$ sufficiently large and $a\ge 1/2$, one can split an active
part in two, retaining the lower mass bound $N^{-1/2}$, so that
\[
 \Psi-\Psi'\gg s^2(H'-H).
\]
Primes denote quantities for the refined partition.
\end{lemma}

\begin{proof}
Write $\Phi=\sum_{U\in\mathcal P}u\phi_U$. For a stationary one-step walk $(X,Y)$ this is the mutual information between $X$ and the part containing $Y$, since $f_U$ is the density of $X$ conditional on $Y\in U$. The removal of newly
inactive parts from the sum for $\Psi$ can only decrease it, so
$\Psi-\Psi'\ge\Phi'-\Phi$. Let $\gamma$ be the maximum of
$(\Phi'-\Phi)/(H'-H)$ over all admissible splits of a single active
part, with maximum zero if there is none. We prove $\gamma\gg s^2$.

Fix an active part $U$. Give $x$ the probability law
$d\nu_U(x)=f_U(x)\,d\pi(x)$. For a subset $S\subseteq U$ put
\[
 q=\frac{\pi(S)}{u},\qquad
 b(x)=\frac{K\mathbf 1_S(x)}{K\mathbf 1_U(x)}
 \quad\text{on the support of }\nu_U.
\]
Thus $\mathbb E_{\nu_U} b=q$. If the split into $S$ and $U\setminus S$
is admissible, substitution in the entropy formulas gives
\[
 H'-H=u h(q),\qquad
 \Phi'-\Phi=u\,\mathbb E_{\nu_U} J(b,q).
\]
Since $h(q)\le q\log(e/q)$, inequality~\eqref{eq:upbinary} gives
\begin{equation}\label{eq:uplocal}
 \mathbb E_{\nu_U}\frac{(b-q)^2}{b+\sqrt q}
 \ll \gamma q+\delta,\qquad \delta=N^{-1/4}.
\end{equation}
This also holds for an inadmissible split, with $0/0=0$. Indeed
$\min(q,1-q)\le N^{-1/2}/u\le\delta$, and the left side is at most
$\mathbb E_{\nu_U}|b-q|\le2\min(q,1-q)$.

We first apply~\eqref{eq:uplocal} to functions $w$ supported on $A$
whose nonzero values are signed powers of two of magnitude at most
$2B$, where $B\ge2$. Write $t_i$ for the distinct nonzero values on
$U$, and use $q_i,b_i$ as above for the level sets of $w$ in $U$.
Put $R^2=\sum_i t_i^2 q_i$. We claim that
\begin{equation}\label{eq:updyad}
 \mathbb E_{\nu_U}\left|\sum_i t_i(b_i-q_i)\right|^2
 \ll \gamma R^2+\delta B^2 .
\end{equation}
The assertion is immediate if $R=0$. For $|t_i|\le R$, the triangle
inequality in $L^2(\nu_U)$ bounds the norm of this portion by
\[
 \sum_{|t_i|\le R}|t_i|\,\|b_i-q_i\|_{L^2(\nu_U)}
 \ll R\sqrt{\gamma+\delta}
\]
by~\eqref{eq:uplocal} and geometric summation. For $|t_i|>R$ use
$\sqrt{q_i}\le R/|t_i|$ and disjointness of the level sets to obtain
\[
 \sum_{|t_i|>R}(b_i+\sqrt{q_i})
 \le 1+\sum_{|t_i|>R} R/|t_i|\ll1.
\]
By weighted Cauchy--Schwarz and~\eqref{eq:uplocal}, the expected square
of this portion is at most a constant times
$\sum_i t_i^2(\gamma q_i+\delta)\ll\gamma R^2+\delta B^2$.
This proves~\eqref{eq:updyad} since $R\le2B$.

At each $x$, $KDw(x)$ is the sum over active $U$ of the expressions
inside the absolute value in~\eqref{eq:updyad}, weighted by
$K\mathbf 1_U(x)$, ignoring zero weights. The weights sum to at most one. Squaring by
convexity and integrating, using
$K\mathbf 1_U\,d\pi=u\,d\nu_U$, yields
\begin{equation}\label{eq:upop}
 \|KDw\|_2^2\ll\gamma\|w\|_2^2+\delta B^2 .
\end{equation}

To test the operator norm take a real unit vector $v$ with $Dv=v$
and $DK^2v=s^2v$. Such a vector exists by taking a top eigenvector of $(KD)^*(KD)=DK^2D$, whose largest eigenvalue $s^2$ is positive. From~\eqref{eq:upwalk}, using
$\|D\|_{\infty\to\infty}\le2$ and $\int |v|\le1$, we get
\[
 s^2\|v\|_\infty\ll p^{-2}+d^{-1}\|v\|_\infty .
\]
Lemma~\ref{lem:uptrace} and $p\gg1/\log N$ allow absorption of the
last term. Thus $\|v\|_\infty\le B=C_1p^{-10}$ for an absolute $C_1$
chosen so $B\ge2$. Round each value of $v$ at random to one of the
two adjacent values in $\{0,\pm1,\pm2,\pm4,\ldots\}$, preserving its
mean and keeping grid values fixed. The resulting $w$ is supported
on $A$ and satisfies $\mathbb E w=v$ and $\mathbb E\|w\|_2^2\le5$
since $|w|\le\max(1,2|v|)$. By convexity and~\eqref{eq:upop},
\[
 s^2=\|KDv\|_2^2\le\mathbb E\|KDw\|_2^2
 \ll \gamma+N^{-1/4}p^{-20}.
\]
The error is $o(p^8)=o(s^2)$ by Lemma~\ref{lem:uptrace} and
$p\gg1/\log N$. Hence $\gamma\gg s^2$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Start with the single part and apply Lemma~\ref{lem:upgain} as long
as $a\ge1/2$. The procedure ends since every refinement is strict.
By the two lemmas, at each step
\[
 e^{-2\Psi'}-e^{-2\Psi}
 \ge 2e^{-2\Psi}(\Psi-\Psi')
 \gg p^8(H'-H).
\]
The left side telescopes to at most one. The final entropy exceeds
$(\log N)/8$ because more than half the mass lies in parts of mass
less than $N^{-1/4}$. Thus $p^8\log N\ll 1$.
Recalling $p=m/(n\sqrt N)$ and $N\asymp n$ proves the theorem.
\end{proof}
\subsection*{Supersaturation and triangle removal}

The argument also gives a count of simple pentagons. In the following statement, $C_4$-freeness allows us to work below the scale $n^{3/2}$ for the number of triangles. For related pentagon counts in linear triple systems above that scale, see Zhang, Guo, Liu, Hu, Ma and Hong~\cite{2612.07047}.

\begin{corollary}\label{cor:super}
There are absolute constants $C,c>0$ with the following property. If a $C_4$-free graph on $n$ vertices contains $m\ge C n^{3/2}/(\log n)^{1/8}$ triangles, it contains at least
\[
 c\,\frac{m^7}{n^8}
\]
simple pentagons. In particular, the same estimate holds for Berge pentagons in a triple system of girth at least five with $m$ triples in this range.
\end{corollary}

\begin{proof}
The triangles are edge-disjoint because there is no $4$-cycle. Keep their union, and perform the splitting and pruning from Theorem~\ref{thm:upper} on this family of triples. Every retained graph edge projects to a distinct original edge. Hence every simple cycle of length four or five projects to a closed trail of the same length. Such a trail in a simple graph must be a cycle, since any decomposition into two nonempty closed trails takes at least six steps. Distinct cycles project to distinct cycles. In particular the resulting graph $G$ is still $C_4$-free.

Keep the notation of the theorem. The first three estimates of~\eqref{eq:upwalk} still hold. We claim $\operatorname{tr}(K^5)\ge c_0p^2$ for a sufficiently small absolute $c_0>0$. Otherwise Lemma~\ref{lem:uptrace} holds unchanged up to constants. Indeed the lower bound there is at least $p^2e^\Psi/(2C_0)$, so $\operatorname{tr}(K^5)<p^2/(4C_0)$ can be absorbed. The rest of the proof uses only the first three estimates and that lemma, giving $p^8\log N\ll1$. This contradicts the hypothesis for $C$ large enough.

Each closed five-walk has weight $O(d^{-5})$, so there are $\gg p^2d^5$ such walks. The noninjective ones number $O(Nd^2)=o(p^2d^5)$ as before. Dividing by ten and projecting back gives the result since $p^2d^5=d^7/N\asymp m^7/n^8$.

For the last assertion, the shadow of a triple system of girth at least five has no $4$-cycle, by the same shortening argument as in Theorem~\ref{thm:upper}. Every simple pentagon in the shadow uses five distinct triples, since shortening repeated triples would give a Berge cycle of length three or four. Its vertices and the unique triples through its edges specify a Berge pentagon.
\end{proof}
\begin{corollary}\label{cor:bound6}
Every $n$-vertex $C_5$-free graph can be made triangle-free by deleting
$O(n^{3/2}/(\log n)^{1/8})$ edges. The same bound holds for $\operatorname{ex}_r(n,6)$ for every fixed $r\ge 3$.
\end{corollary}
\begin{proof}
Following the reduction of Conlon, Fox, Sudakov and Zhao~\cite{2004.10180}, take a maximal family of edge-disjoint triangles and regard its members as triples. They form a linear hypergraph. In a shortest Berge cycle of length $\ell\in\{3,4,5\}$, the third vertices of the witnessing triples would all be distinct and outside the cycle. Indeed, consecutive triples meet only in the specified vertex, and an intersection of nonconsecutive triples would give a shorter Berge cycle. Replacing $5-\ell$ cycle edges by the two-edge paths through their third vertices now gives a simple pentagon, a contradiction. Theorem~\ref{thm:upper} bounds the size of the family, and deleting all its edges meets every triangle. For the hypergraph assertion choose three vertices from each $r$-edge. Linearity ensures distinct triples, and the incidence graph only loses edges.
\end{proof}

\clearpage
\phantomsection


\begin{thebibliography}{99}
\bibitem{pnp-P000076} \projectref{P000076}{Odd cycles, cliques and domination exponents}{Jonathan Noel is listed as a team member. }
\end{thebibliography}
\end{document}